\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathcal{N}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Distinct weights do not force iterative graph normalization\\ to reach a maximal independent set}
\hypersetup{pdftitle={Distinct weights do not force iterative graph normalization to reach a maximal independent set},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 27 December 2026}
\maketitle
\begin{abstract}
Iterative graph normalization repeatedly divides each vertex weight of a graph by the total weight of the closed neighborhood and then applies an activation function. Guigues conjectured that, with a suitable non-linear activation function, the iteration converges to a maximal independent set whenever the initial weights are pairwise distinct. We show that this fails for every continuous activation function, already on the path with three vertices. More precisely, for every continuous activation function, all pairwise distinct positive initial weights lead to maximal independent sets if and only if the graph is a disjoint union of complete graphs. The proof is a connectedness argument: raising the weight of one vertex changes the winner, and the sets of initial weights with a given winner are open. The theorem is formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $G$ be a finite simple graph with vertex set $V$, and let $x \in \R^V$ be a vector of nonnegative weights such that every closed neighborhood contains a vertex of positive weight. Such a vector is called \emph{normalizable}. Its normalization is the vector $\N(x)$ with
\[
\N(x)_i = \frac{x_i}{x_i+\sum_{j \sim i}x_j} \qquad (i \in V).
\]
Guigues~\cite{g1} introduced \emph{iterative graph normalization} as a differentiable heuristic for the maximum weight independent set problem. After each normalization an activation function $h$ is applied to every weight, so the iteration is $x^{(0)} = w$ and $x^{(k+1)} = h(\N(x^{(k)}))$. By~\cite[Definition~2.3]{g1}, an \emph{activation function} is a function $h\colon[0,1]\to[0,1]$ with $h(0) = 0$ and $h(1) = 1$ such that
\begin{enumerate}
\item[(a)] $h$ is strictly convex on $[0,1]$, or
\item[(b)] $h(1/2) = 1/2$, and $h$ is strictly convex on $[0,1/2]$ and strictly concave on $[1/2,1]$.
\end{enumerate}
Examples are $h(u) = u^a$ with $a > 1$ and rescaled sigmoid functions. The indicator vectors of maximal independent sets are fixed points of the iteration, and Guigues proved that they are attractive under suitable conditions on~$h$. He also proved convergence on complete graphs, and stated two conjectures.
\begin{quote}
\textbf{Conjecture 1.1.} Iterative graph normalization always converges.

\textbf{Conjecture 1.2.} For any node-weighted graph with all distinct weights, iterative graph normalization with a suitable non-linear activation converges to a maximal independent set of the graph.
\end{quote}
Convergence to a maximal independent set $S$ means convergence to its indicator vector $\mathbf 1_S$. The condition on the weights in Conjecture~1.2 excludes ties: on a single edge with two equal weights the weights stay equal forever. We show that it does not exclude them on other graphs.

\begin{theorem}\label{thm:main}
Let $h$ be a continuous activation function and let $G$ be a finite simple graph. The following are equivalent.
\begin{enumerate}
\item[(i)] For all pairwise distinct positive weights $w$, the iteration with activation function $h$ that starts at $w$ converges to a maximal independent set of~$G$.
\item[(ii)] $G$ is a disjoint union of complete graphs.
\end{enumerate}
\end{theorem}

So if $G$ has a vertex with two non-adjacent neighbors, then no continuous activation function is suitable for~$G$, and Conjecture~1.2 is false for continuous activation functions. The smallest example is the path with three vertices.

\paragraph{Example.} Let $G$ be the path with vertices $a$, $b$, $c$ in this order and let $h(u) = u^2$. Give $a$ and $c$ the weights $1$ and $2$ and let $t > 2$ be the weight of~$b$. In a numerical experiment, the iteration converges to $\{a,c\}$ for $t < t^*$ and to $\{b\}$ for $t > t^*$, where $t^* \approx 2.747140$. For $t = t^*$ the weights approach $(0,\frac14,\frac14)$: vertex $a$ loses, and $b$ and $c$ end in a tie.

\paragraph{Relation to earlier work.}
Conjecture~1.1 is not affected by our result. Without an activation function (that is, for $h(u) = u$) it was proved by Guigues in a later paper~\cite[Theorem~2]{g2}, and~\cite[Lemma~1]{g2} contains~\cite[Conjecture~8.1]{g1}. In~\cite{g2} the activation function is replaced by a parameter $\gamma > 1$ that multiplies the weights of the neighbors in the denominator. According to~\cite[Theorem~4]{g2}, every sequence that starts at a normalizable point then converges to a maximal independent set. Taken literally, this has exceptions of the same kind. For the graph with one edge, both node weights of the problem equal to~$1$, and the starting point $(1,1)$, every later point is $(\frac1{1+\gamma},\frac1{1+\gamma})$. Fractional fixed points are repulsive for $\gamma > 1$ by the same theorem, but this does not rule out that single orbits converge to them. The analogous statement for almost all starting points is not considered here.

\section{Activation functions}
\begin{lemma}\label{lem:act}
Let $h$ be an activation function.
\begin{enumerate}
\item[(a)] $h(u) > 0$ for $0 < u \le 1$, and $h(u) \le u$ for $0 \le u \le \frac12$.
\item[(b)] $h(u)\,v \le u\,h(v)$ for $0 \le u \le \frac13$ and $\frac12 \le v \le 1$.
\item[(c)] There is $\rho < 1$ such that $h(u) \le \rho u$ for $0 \le u \le \frac14$.
\end{enumerate}
\end{lemma}
\begin{proof}
If $h$ is convex on $[0,s]$, then $h(0) = 0$ implies $h(u)\,v \le u\,h(v)$ for $0 \le u \le v \le s$. If $h$ is strictly convex on $[0,s]$, then $2h(v/2) < h(v)$ for $0 < v \le s$. In both cases of the definition, $h$ is strictly convex on $[0,\frac12]$ and $h(\frac12) \le \frac12$. This gives $h(u) \le u$ on $[0,\frac12]$. Moreover $h(v) > 2h(v/2) \ge 0$ for $0 < v \le \frac12$, and $4h(\frac14) < 2h(\frac12) \le 1$, so (c) holds with $\rho = 4h(\frac14)$. In case~(a) of the definition, the first inequality for $s = 1$ gives~(b), and $h(v) > 2h(v/2) \ge 0$ holds for all $v > 0$. In case~(b) of the definition, concavity gives $h(v) \ge v$ on $[\frac12,1]$. So $h(v) > 0$ there, and $h(u)\,v \le uv \le u\,h(v)$ for $u \le \frac13$.
\end{proof}

From now on let $h$ be a continuous activation function and $F(x) = h(\N(x))$. If $x$ is normalizable, then $x_i > 0$ implies $F(x)_i > 0$ by Lemma~\ref{lem:act}(a), so $F(x)$ is normalizable. Hence all iterates $F^k$ are defined and continuous on the set of normalizable vectors.

\begin{lemma}\label{lem:trap}
There are $\delta,\varepsilon > 0$, depending only on $h$ and $|V|$, with the following property. For $v \in V$ let $T_v$ be the open set of all $x$ with $x_v > 1-\delta$ and $x_j < \varepsilon$ for all $j \sim v$. If $x \in T_v$ is normalizable, then $F^k(x)_v \to 1$ and $F^k(x)_j \to 0$ for all $j \sim v$.
\end{lemma}
\begin{proof}
Take $\rho$ from Lemma~\ref{lem:act}(c), let $\delta = \frac{1-\rho}2$ and $r = \rho/(1-\delta)$. Then $\delta \le \frac12$ and $r = \frac{2\rho}{1+\rho} < 1$. Since $h$ is continuous at~$1$, there is $\eta > 0$ with $h(u) > 1-\delta$ for $u > 1-\eta$. Choose $\varepsilon \le \frac18$ with $2|V|\varepsilon < \eta$. Let $x \in T_v$. Then $\sum_{j \sim v}x_j \le |V|\varepsilon$, so $\N(x)_v \ge 1-2|V|\varepsilon > 1-\eta$ and $F(x)_v > 1-\delta$. For $j \sim v$ we have $\N(x)_j \le x_j/x_v \le 2\varepsilon \le \frac14$, and hence
\[
F(x)_j \le \rho\,\frac{x_j}{x_v} \le r\,x_j .
\]
So $F(x) \in T_v$, and by induction $F^k(x)_j \le r^k\varepsilon$ for all $k$ and all $j \sim v$. It follows that $\N(F^k(x))_v \to 1$, and $F^{k+1}(x)_v \to 1$ by continuity.
\end{proof}

\section{Proof of the theorem}
\begin{lemma}\label{lem:star}
Let $b \in V$, and let $S$ be a maximal independent set that contains two neighbors $a \ne c$ of~$b$. Let $p$ be the vector with $p_i = 1$ for $i \in S\cup\{b\}$ and $p_i = 0$ otherwise. Then $F^k(p) \in T_a$ for some~$k$.
\end{lemma}
\begin{proof}
The vector $p$ is normalizable, since every vertex outside $S$ has a neighbor in~$S$. We show by induction that $x = F^k(p)$ has the following form: $x_j = 0$ for $j \notin S\cup\{b\}$, all neighbors of $b$ in $S$ have the same weight $y > 0$, and $x_b = z$ with $0 \le z \le (\frac23)^ky$. This is clear for $k = 0$. Suppose it holds for~$k$. The zeros remain. A neighbor $j \in S$ of $b$ has no neighbor in $S$, so $\N(x)_j = \frac{y}{y+z} =: v$, and $v \ge \frac12$ since $z \le y$. The vertex $b$ has at least the two neighbors $a$ and $c$ in~$S$. So $u := \N(x)_b$ satisfies
\[
u \le \frac{z}{z+2y} \le \frac13 \qquad\text{and}\qquad \frac uv \le \frac{z}{y}\cdot\frac{y+z}{z+2y} \le \frac23\cdot\frac zy \le \Bigl(\frac23\Bigr)^{k+1} .
\]
By Lemma~\ref{lem:act}(b) we get $h(u) \le \frac uv\,h(v) \le (\frac23)^{k+1}h(v)$. This completes the induction. As $k \to \infty$ we have $z/y \to 0$. So $F^{k+1}(p)_a = h(\frac{y}{y+z}) \to h(1) = 1$, and the weight of $b$ tends to~$0$. All other neighbors of $a$ have weight~$0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose first that $G$ is not a disjoint union of complete graphs. Then there is a vertex $b$ with two non-adjacent neighbors $a \ne c$. Let $S$ be a maximal independent set that contains $a$ and~$c$, and let $p$ and $k$ be as in Lemma~\ref{lem:star}. Since $F^k$ is continuous and $T_a$ is open, there is a vector $w$ close to $p$ with pairwise distinct positive entries such that $F^k(w) \in T_a$ and $w_b > w_i$ for all $i \ne b$. For $t \ge w_b$ let $w(t)$ be the vector that we get from $w$ if we replace the entry at $b$ by~$t$. The entries of $w(t)$ are positive and pairwise distinct for all $t \ge w_b$.

Suppose that for every $t \ge w_b$ the iteration starting at $w(t)$ converges to a maximal independent set~$S_t$. Let $A$ be the set of all $t \in [w_b,\infty)$ such that $F^m(w(t)) \in T_b$ for some~$m$, and let $B$ be the set of all $t$ such that $F^m(w(t)) \in T_v$ for some $m$ and some $v \sim b$. Both sets are open in $[w_b,\infty)$ by continuity. If $b \in S_t$, then $\mathbf 1_{S_t} \in T_b$, so $t \in A$. If $b \notin S_t$, then $b$ has a neighbor $v \in S_t$, and $\mathbf 1_{S_t} \in T_v$, so $t \in B$. Hence $A\cup B = [w_b,\infty)$. By Lemma~\ref{lem:trap}, the weight of $b$ tends to $1$ for $t \in A$ and to $0$ for $t \in B$, so $A$ and $B$ are disjoint. We have $w_b \in B$ by the choice of~$w$. If $t$ is large, then $\N(w(t))_b$ is close to $1$ and $\N(w(t))_j$ is close to $0$ for all $j \sim b$, so $F(w(t)) \in T_b$ and $t \in A$. So the interval $[w_b,\infty)$ is the union of two disjoint nonempty open subsets, which is a contradiction. Hence (i) does not hold.

Now let $G$ be a disjoint union of complete graphs, and let $w$ have pairwise distinct positive entries. The iteration acts on each component separately. On a complete graph with a unique vertex of maximal weight it converges to the indicator vector of this vertex by the theorem of Guigues~\cite{g1}. So on $G$ it converges to the indicator vector of the set that consists of the vertex of maximal weight in each component. This is a maximal independent set.
\end{proof}

\begin{remark}
The set of exceptional starting points is not small in the sense of dimension. In the first part of the proof, $w$ can be any vector in a nonempty open subset of $\R^V$, and for each such $w$ there is a $t$ for which $w(t)$ is exceptional. So the projection of the set of exceptional vectors with pairwise distinct entries along the coordinate of $b$ contains a nonempty open subset of $\R^{V\setminus\{b\}}$. Since projections do not increase the Hausdorff dimension, the dimension of this set is at least $|V|-1$. We do not know whether the set always has Lebesgue measure zero.
\end{remark}

\begin{remark}
Definition~2.3 of~\cite{g1} does not mention continuity, but it leaves little room. An activation function of type~(a) is continuous on $[0,1)$. If it is not continuous at~$1$, then $L = \sup_{u<1}h(u) < 1$, and on a connected graph with at least two vertices for positive initial weights all later weights are at most $L$, so the iteration never converges to a maximal independent set. An activation function of type~(b) is continuous except possibly at~$\frac12$. Theorem~\ref{thm:main} does not cover functions that jump at~$\frac12$.
\end{remark}

\section{Formalization in Lean~4}\label{sec:formal}
{\raggedright Theorem~\ref{thm:main} is formalized in Lean~4 (v4.36.0)~\cite{lean} with Mathlib~\cite{mathlib}. The definitions of the iteration and of activation functions, and the theorem on complete graphs, come from the formalization of~\cite{g1} in the repository \emph{formal-papers-2020}~\cite{fp}, where Conjecture~1.2 is listed as open. The code is in the directory \path{graph-normalization} of \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \texttt{c9cee051b70105a5e742446f3fefa53c7006c23f}. The main theorems are:\par}
{\footnotesize
\begin{verbatim}
theorem Ign.main (G : SimpleGraph V) (hh : IsActivationFun h)
    (hcont : ContinuousOn h (Set.Icc 0 1)) :
    (forall w : V -> R, (forall i, 0 < w i) -> Function.Injective w ->
      exists S : Set V, Maximal G.IsIndepSet S /\
        Tendsto (fun k => actGraphNormIter G h k w) atTop (nhds (indVec S))) <->
    forall a b c, G.Adj b a -> G.Adj b c -> a != c -> G.Adj a c
theorem Ign.path3 : not exists h : R -> R,
    IsActivationFun h /\ ContinuousOn h (Set.Icc 0 1) /\
    forall w : Fin 3 -> R, (forall i, 0 < w i) -> Function.Injective w ->
      exists S : Set (Fin 3), Maximal (SimpleGraph.pathGraph 3).IsIndepSet S /\
        Tendsto (fun k => actGraphNormIter (SimpleGraph.pathGraph 3) h k w) atTop
          (nhds (indVec S))
\end{verbatim}
}
(ASCII notation is used above for readability; the Lean source uses Unicode symbols.) Here \texttt{V} is a finite type. The last line of \texttt{Ign.main} says that any two distinct neighbors of a vertex are adjacent, which means that the graph is a disjoint union of complete graphs. The formal statement \texttt{conjConvergenceToMIS} of Conjecture~1.2 in~\cite{fp} does not require continuity of~$h$, so \texttt{Ign.path3} refutes the version of it in which $h$ is continuous. The formal proof follows the text above. The file \path{Proofs/Check/IgnCheck.lean} runs \texttt{\#print axioms} on the main theorems and outputs only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, no \texttt{native\_decide}, and no additional axiom. The example and the comments on~\cite{g2} in the introduction and the two remarks are not formalized.

We searched for earlier results on 27 December 2026 on arXiv, Zenodo, DataCite, OpenAlex, and GitHub, and with a web search. The works that cite~\cite{g1} according to OpenAlex are not related to the conjectures. We found no earlier solution of Conjecture~1.2.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, and Gemini, Google; Version~1 was reviewed with Gemini) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.


\begin{thebibliography}{9}\raggedright\footnotesize\setlength{\itemsep}{1pt}
\bibitem{fp} Google DeepMind, formal-papers-2020, directory \texttt{arxiv/2012.07764}, commit \texttt{de9e0070}. \url{https://github.com/google-deepmind/formal-papers-2020}.
\bibitem{g1} L.~Guigues, Concerning iterative graph normalization and maximum weight independent sets, \href{https://arxiv.org/abs/2012.07764}{arXiv:2012.07764}, 2020.
\bibitem{g2} L.~Guigues, Graph normalization: fast binarizing dynamics for differentiable MWIS, \href{https://arxiv.org/abs/2605.05330}{arXiv:2605.05330}, 2026.
\bibitem{mathlib} The mathlib Community, The Lean mathematical library, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.
\bibitem{lean} L.~de~Moura and S.~Ullrich, The Lean~4 theorem prover and programming language, in \emph{Automated Deduction -- CADE 28}, Lecture Notes in Computer Science 12699, Springer, 2021, pp.~625--635. \href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.
\end{thebibliography}
\end{document}